\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The shell of an H-normal matrix is convex with polyhedral closure}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathcal E}
\newcommand{\Alg}{\mathcal R}
\newcommand{\mm}{\mathfrak m}
\newcommand{\iu}{\mathrm i}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\imp}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\shell}{S_H^+(A)}
\newcommand{\file}[1]{\texttt{#1}}

\title[Shells of $H$-normal matrices]{The shell of an $H$-normal matrix is convex with polyhedral closure}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $H$ be a Hermitian matrix and $[x,y]=y^*Hx$. The shell of a square matrix $A$ with respect to $H$ is the set of
all points $([Av,v],[Av,Av])$ in $\mathbb C\times\mathbb R$ with $[v,v]=1$. For $H=I$ this is the Davis-Wielandt shell, which is
a polyhedron if and only if $A$ is normal. Bolotnikov, Li, Meade, Mehl and Rodman conjectured in 2002 that for every
$H$-normal matrix $A$ the shell is convex and its closure is a polyhedral set. They proved this for matrices of order
at most $3$, for positive semidefinite $H$, and for invertible $H$ with one positive eigenvalue. We prove the
conjecture for all Hermitian matrices $H$, including singular ones. The main step is a theorem on four Hermitian
forms: if a linear operator $A$ commutes with an adjoint for a possibly degenerate form $[\cdot,\cdot]$, then the
vectors $([v,v],[Av,v],[Av,Av])$ form a convex cone. There is no useful canonical form for $H$-normal matrices, so we
work with the algebra generated by $A$ and its adjoint. A vector with prescribed values of the four forms is built in
steps along the powers of the nilpotent radical of this algebra, and in all steps except the first one only linear
equations have to be solved.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Numerical ranges and shells}

The numerical range of a matrix $A\in\CC^{n\times n}$ is the set of all numbers $x^*Ax$ with $x\in\CC^n$ and $x^*x=1$. It is
convex by the theorem of Toeplitz and Hausdorff. If $A$ is normal, it is the convex hull of the eigenvalues, but for
$n\ge5$ the converse is not true \cite[Chapter 1]{HJ}. More information is contained in the set
\[
  S(A)=\{(x^*Ax,\,x^*A^*Ax): x\in\CC^n,\ x^*x=1\}\subset\CC\times\RR ,
\]
the \emph{shell} or \emph{Davis-Wielandt shell} of $A$ \cite{Wi,Da1,Da2}. Its projection to the first entry is the numerical
range, and the second entry is the square of the length of $Ax$. Now normal matrices can be recognized: $A$ is normal if
and only if $S(A)$ is a polyhedron, that is, the convex hull of finitely many points. These are the points
$(\lambda,|\lambda|^2)$ for the eigenvalues $\lambda$ of $A$ \cite{Da1}, \cite[Theorem 4.4]{BLMMR}.

\subsection{Indefinite inner products}

Let $H$ be a Hermitian $n\times n$ matrix, and let $[x,y]=y^*Hx$ for $x,y\in\CC^n$. The number $[x,x]$ is real, but it can be
negative, or $0$ for a vector $x\ne0$, and one speaks of an indefinite inner product. We always assume that $H$ is not
negative semidefinite, so that $[x,x]>0$ for some $x$. Bolotnikov, Li, Meade, Mehl and Rodman \cite{BLMMR} introduced the
shell of $A$ with respect to $H$,
\[
  \shell=\{([Av,v],\,[Av,Av]): v\in\CC^n,\ [v,v]=1\}\subset\CC\times\RR .
\]
For $H=I$ it is the set $S(A)$. If $H$ is invertible, then $A$ has an adjoint with respect to the form, namely
$A^{[*]}=H^{-1}A^*H$. It is determined by $[Ax,y]=[x,A^{[*]}y]$ for all $x$ and $y$. The matrix $A$ is called $H$-normal if it
commutes with $A^{[*]}$, which means $A^*HA=HAH^{-1}A^*H$. For a singular matrix $H$ there may be no adjoint. As in
\cite[(2.5)]{BLMMR} we call $A$ in general $H$-\emph{normal} if
\begin{equation}\label{eq:normal}
  A^*HA=HAH^+A^*H,
\end{equation}
where $H^+$ is the Moore-Penrose inverse of $H$.

Table~\ref{tab:three} shows the shell of
$A=\bigl(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\bigr)$ for three matrices $H$, one of them
$Z=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$. For $H=I$ and $H=\diag(1,-1)$ it is a surface that is not
convex. For $H=Z$ the matrix $A$ is $H$-normal, and the shell is convex, but neither closed nor bounded \cite[Section 5]{BLMMR}.

\begin{table}[ht]
\centering
\begin{tabular}{ccl}
\toprule
$H$ & is $A$ $H$-normal? & $\shell$ as a set of points $(z,r)\in\CC\times\RR$\\
\midrule
$I$ & no & the sphere $|z|^2=r(1-r)$\\
$\diag(1,-1)$ & no & the sheet $r\ge0$ of the hyperboloid $|z|^2=r(1+r)$\\
$Z$ & yes & the open half line $z>0$, $r=0$\\
\bottomrule
\end{tabular}
\caption{One matrix and three inner products.}
\label{tab:three}
\end{table}

\subsection{The conjecture}

A subset of a real vector space is called \emph{polyhedral} if it is the whole space or the intersection of finitely many closed half
spaces.

\begin{conjecture}[{\cite[Conjecture 5.1]{BLMMR}}]\label{conj}
$\shell$ is convex and the closure of $\shell$ is a polyhedral set for every $H$-normal matrix $A$.
\end{conjecture}

The conjecture was known in the following cases \cite{BLMMR}: for order $n\le3$ (Theorem 5.7); for invertible $H$ with exactly one
positive eigenvalue (Theorem 5.10); for positive semidefinite $H$, where the shell is a polyhedral set if and only if $A$ is
$H$-normal (Theorems 4.4 and 4.5); for matrices $H$, $F$ and $G$ that are diagonalized by one congruence, where $HA=F+\iu G$ with
Hermitian $F$ and $G$ (Theorem 3.4); and for one upper triangular Toeplitz block and certain pairs of such blocks (Theorems 5.4
and 5.6). For one positive eigenvalue there is a list of all $H$-normal matrices by Gohberg and Reichstein \cite{GR}. In general
such a list is out of reach: to find a canonical form for $H$-normal matrices is as difficult as to classify pairs of commuting
matrices up to simultaneous similarity \cite{GR}, \cite[p.~51]{Me}.

The shell is given by the four Hermitian forms $[v,v]$, $\re[Av,v]$, $\imp[Av,v]$ and $[Av,Av]$. The image of $\CC^n$ under
three Hermitian forms is always convex \cite[Theorem 3.2(a)]{LR}. So the numerical range $W_H^+(A)$ with respect to $H$, which is
the projection of the shell to $\CC$, is convex for every matrix $A$ \cite{LTU}. For four forms this is not true in general
\cite[Theorem 3.3]{LR}, as the first two lines of Table~\ref{tab:three} show. For $n\ge3$ it is true if some real linear
combination of the four forms is positive definite, because the joint numerical range of three Hermitian matrices of order $n\ge3$
is convex by a theorem of Au-Yeung and Tsing \cite{AT} (quoted from \cite[Section 1]{NBP}). So Theorem~\ref{thm:cone} below says
something new only if there is no such combination, or in dimension $2$. Nakazato, Bebiano and da Provid\^encia
\cite[Theorems 3.1 and 3.3]{NBP} relate the convexity of the joint numerical range of four matrices to that of a joint numerical range for an
indefinite inner product. They do not treat $H$-normal matrices. We found no later work on Conjecture~\ref{conj}.
Bebiano and da Provid\^encia \cite{BP} determined the shells of matrices that satisfy a quadratic equation, which in general are
not $H$-normal.

\subsection{Results}

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj} is true: let $H$ be a Hermitian matrix that is not negative semidefinite, and let $A$ be an $H$-normal
matrix. Then $\shell$ is convex, and its closure is a polyhedral set.
\end{theorem}

This follows from a theorem on quadratic maps, in which the form may be degenerate.

\begin{theorem}\label{thm:cone}
Let $V$ be a finite-dimensional complex vector space with a Hermitian form $[\cdot,\cdot]$, which may be degenerate. Let $A$
and $A'$ be commuting linear operators on $V$ with $[Au,v]=[u,A'v]$ for all $u,v\in V$. Then the set of all vectors
$([v,v],\,[Av,v],\,[Av,Av])\in\RR\times\CC\times\RR$ with $v\in V$ is a convex cone.
\end{theorem}

Linear images of polyhedral sets are polyhedral \cite[Theorem 19.3]{Ro}. So for $H$-normal matrices $A$ the closure of $W_H^+(A)$ is a
polyhedral subset of the plane. An analogue for $W_H^+(A)$ of the fact that the numerical range of a normal matrix is the convex
hull of its eigenvalues was asked for in \cite[p.~16, Question 1]{LTU}; see also the thesis \cite{Sze} on polygonal numerical ranges.

\subsection{The idea of the proof}

Let $\Phi(v)=([v,v],[Av,v],[Av,Av])$. We have to show that every sum $p$ of values of $\Phi$ is a value of $\Phi$. If $p$ lies on the
relative boundary of the convex cone generated by the values, a supporting hyperplane leads to a smaller subspace that is invariant
under $A$ and $A'$, and we use induction. If $p$ lies in the relative interior, it is a sum of values at vectors that span $V$,
and we can treat the joint generalized eigenspaces of $A$ and $A'$ separately (Section~\ref{sec:reduction}). If the eigenvalues of
$A$ and $A'$ are not conjugate to each other, there is enough freedom to solve all equations at once (Section~\ref{sec:double}). The
main case is a single joint eigenvalue $(a,\bar a)$ (Section~\ref{sec:simple}). The same algebra shows that the dual cone is
polyhedral (Section~\ref{sec:closure}). In Section~\ref{sec:proof} we prove Theorem~\ref{thm:main}, also for singular $H$.

\section{Preliminaries}

\subsection{Hermitian forms}

All vector spaces have finite dimension. Let $f$ be a Hermitian form on a complex vector space $U$, linear in the first and
conjugate linear in the second argument. We write $f(u)$ for $f(u,u)$. The \emph{radical} of $f$ is the space of all $u$ with
$f(u,u')=0$ for all $u'\in U$, and $f$ is \emph{degenerate} if its radical is not $0$. We call $f$ \emph{indefinite} if $f(u)$ takes
positive and negative values. If $f$ is not indefinite, then $f(u)=0$ only for $u$ in the radical, by the Cauchy-Schwarz
inequality. In particular, $f=0$ if $f(u)=0$ for all $u$. A \emph{convex cone} is a convex set that contains with every point $p$ all
points $tp$ with $t\ge0$.

\begin{lemma}[Toeplitz and Hausdorff]\label{lem:TH}
Let $f_1$ and $f_2$ be Hermitian forms on $U$. Then $\{(f_1(u),f_2(u)): u\in U\}$ is a convex cone in $\RR^2$.
\end{lemma}

\begin{proof}
Let $U=\CC^d$. For the vectors $u$ of length $1$ these points form the numerical range of a matrix, which is convex. All other points are
nonnegative multiples of them.
\end{proof}

\begin{lemma}\label{lem:span}
Let $f\ne0$ be a Hermitian form on $U$, and let $u_1,\dots,u_M$ be vectors that span $U$ with $f(u_1)+\dots+f(u_M)=0$. Then $f$
is indefinite.
\end{lemma}

\begin{proof}
Otherwise all $f(u_\nu)$ are $0$. Then all $u_\nu$ lie in the radical of $f$, and $f=0$.
\end{proof}

\begin{lemma}\label{lem:zeros}
Let $f$ be an indefinite Hermitian form on $U$, let $Z$ be the set of its zeros, and let $Z'$ be the set of all $u\in Z$ that are
not in the radical of $f$.
\begin{enumerate}
\item[(a)] $Z$ is not contained in the union of finitely many proper complex subspaces of $U$.
\item[(b)] $Z'$ is connected, and every point of $Z$ is a limit of points of $Z'$.
\end{enumerate}
\end{lemma}

\begin{proof}
We choose coordinates $u=(x,y,w)$ with $x\in\CC^p$, $y\in\CC^q$ and $w\in\CC^r$ such that $f(u)=|x|^2-|y|^2$. Then $p,q\ge1$.

(a) Since $f$ is indefinite, $Z'$ is not empty. At a point of $Z'$ the derivative of $f$ is not $0$. So near this point $Z$ is a smooth
hypersurface of real dimension $2\dim U-1$. A finite union of proper complex subspaces has at most the real dimension $2\dim U-2$.

(b) The set $Z'$ is given by $|x|=|y|\ne0$. It is a continuous image of the product of a half line, the spheres $|x|=1$ and
$|y|=1$, and $\CC^r$, which are connected. The other points of $Z$ are the points $(0,0,w)$. Such a point is the limit of
$(\varepsilon x,\varepsilon y,w)$ for $|x|=|y|=1$ and $\varepsilon\to0$.
\end{proof}

\subsection{Normal pairs}

Let $V$ be a complex vector space with a Hermitian form $[\cdot,\cdot]$, which may be degenerate. A \emph{normal pair} on $V$
consists of two commuting linear operators $A$ and $A'$ on $V$ with $[Au,v]=[u,A'v]$ for all $u,v\in V$. Complex conjugation gives
$[A'u,v]=[u,Av]$. If the form is not degenerate, then $A'$ is determined by $A$. It is the adjoint of $A$. For a normal pair let
\[
  \Phi(v)=([v,v],\,[Av,v],\,[Av,Av])\in\EE:=\RR\times\CC\times\RR\qquad(v\in V).
\]
The linear functionals on the real vector space $\EE$ are the maps $(h,z,r)\mapsto\alpha h+\re(\beta z)+\gamma r$ with
$l=(\alpha,\beta,\gamma)\in\EE$. We denote this functional by $l$ as well, and we put
$B_l=\alpha+\frac12(\beta A+\bar\beta A')+\gamma A'A$. Since $[A'v,v]$ is the complex conjugate of $[Av,v]$ and $[A'Av,v]=[Av,Av]$, we have
\begin{equation}\label{eq:lPhi}
  l(\Phi(v))=[B_lv,v]\qquad\text{and}\qquad [B_lu,v]=[u,B_lv] .
\end{equation}
The operators $B_l$ commute with $A$ and $A'$. We shall use the following facts.
\begin{enumerate}
\item[(F1)] The restrictions of $A$ and $A'$ to an \emph{invariant} subspace, that is, one which $A$ and $A'$ map to itself, form a normal pair. The form can
become degenerate there.
\item[(F2)] The radical $V_0$ of the form is invariant. So $A$ and $A'$ induce a normal pair on $V/V_0$, where the form is not degenerate, and $\Phi(v)$ depends only
on the class of $v$ in $V/V_0$.
\item[(F3)] If $V$ is the orthogonal sum of invariant subspaces, then $\Phi(v)$ is the sum of the values of $\Phi$ at the components
of $v$ in these subspaces.
\item[(F4)] Let $\lambda,\omega\in\CC$ and $|\omega|=1$. Then $(A-\lambda,A'-\bar\lambda)$ and $(\omega A,\bar\omega A')$ are
normal pairs. Their maps $\Phi$ are obtained from the map $\Phi$ of $(A,A')$ by the invertible linear maps
$(h,z,r)\mapsto(h,\,z-\lambda h,\,r-2\re(\bar\lambda z)+|\lambda|^2h)$ and $(h,z,r)\mapsto(h,\omega z,r)$ of $\EE$.
\end{enumerate}

\section{Reduction to blocks}\label{sec:reduction}

Let $(A,A')$ be a normal pair on a space $V\ne0$ with a form that is not degenerate. We call $V$ a \emph{block} if it is not the orthogonal sum of two
invariant subspaces different from $0$. In general $V$ is an orthogonal sum of blocks, and the form is not degenerate on
any of them.

\begin{lemma}\label{lem:blocks}
Every block $W$ is either a \emph{simple block}, which means that $A-a$ and $A'-\bar a$ are nilpotent on $W$ for some $a\in\CC$, or a \emph{double
block}, which means that $W=W'\oplus W''$ with invariant subspaces $W',W''\ne0$ on which the form vanishes, and that there are $a,k\in\CC$ with $k\ne\bar a$
such that $A-a$ and $A'-k$ are nilpotent on $W'$.
\end{lemma}

\begin{proof}
Let $n=\dim W$, and for $a,k\in\CC$ let $W_{a,k}$ be the space of all $w\in W$ with $(A-a)^nw=(A'-k)^nw=0$. Since $A$ and $A'$ commute, $W$ is the
direct sum of the spaces $W_{a,k}$ that are not $0$, and these are invariant. For $u\in W_{a,k}$ and $v\in W_{a',k'}$ we have
$0=[(A-a)^nu,v]=[u,(A'-\bar a)^nv]$. If $k'\ne\bar a$, then $A'-\bar a$ is invertible on $W_{a',k'}$, and so the two spaces are orthogonal. The same
is true if $a'\ne\bar k$. Hence $W$ is the orthogonal sum of spaces $W_{a,\bar a}$ and of spaces $W_{a,k}\oplus W_{\bar k,\bar a}$ with $k\ne\bar a$, on whose
two parts the form vanishes. Since $W$ is a block, there is only one summand. In the second case both parts are different from $0$, because the form
is not degenerate.
\end{proof}

\begin{proposition}\label{prop:block}
Let $W$ be a block, and let $w_1,\dots,w_M$ be vectors that span $W$. Then there is a vector $w\in W$ with
$\Phi(w)=\Phi(w_1)+\dots+\Phi(w_M)$.
\end{proposition}

We prove this in Sections~\ref{sec:double} and~\ref{sec:simple}. Here we show that it implies Theorem~\ref{thm:cone}.

\begin{proof}[Proof of Theorem~\ref{thm:cone} from Proposition~\ref{prop:block}]
Let $C$ be the set of all finite sums $\Phi(v_1)+\dots+\Phi(v_M)$ with $v_\nu\in V$. Since $\Phi(tv)=t^2\Phi(v)$ for real $t$, it is a
convex cone. We show by induction on the dimension of $V$ that $C=\Phi(V)$. For $V=0$ this is clear. If the form is degenerate, we divide by
its radical and use (F2) and the induction hypothesis. So let the form be not degenerate, and let $p\in C$.

First suppose that $p=\Phi(v_1)+\dots+\Phi(v_M)$ is not in the relative interior of $C$. Then there is a supporting hyperplane, that
is, a linear functional $l$ on $\EE$ with $l\ge0$ on $C$ and $l(p)=0$ that is not identically $0$ on $C$ \cite[Theorem 11.6]{Ro}. By
\eqref{eq:lPhi} the Hermitian form $[B_lu,v]$ is positive semidefinite and not $0$. The numbers $[B_lv_\nu,v_\nu]$ have the
sum $l(p)=0$. So all of them are $0$, and the vectors $v_\nu$ lie in the radical of this form. Since $[\cdot,\cdot]$ is not
degenerate, this radical is the kernel of $B_l$. It is invariant and different from $V$. By the induction hypothesis
$p\in\Phi(\ker B_l)$.

Now let $p$ be in the relative interior of $C$. Let $e_1,\dots,e_n$ be a basis of $V$ and $e=\Phi(e_1)+\dots+\Phi(e_n)$. There is a
number $t>1$ such that $p_1=tp-(t-1)e$ is in $C$ \cite[Theorem 6.4]{Ro}. Then $p=t^{-1}p_1+(1-t^{-1})e$ is a sum of values of $\Phi$ at
finitely many vectors, and nonzero multiples of $e_1,\dots,e_n$ are among them. So $p=\Phi(v_1)+\dots+\Phi(v_M)$ with vectors $v_\nu$ that
span $V$. Let $V$ be the orthogonal sum of the blocks $W_1,\dots,W_m$, and let $w_{i,\nu}$ be the component of $v_\nu$ in $W_i$. For every $i$ the
vectors $w_{i,1},\dots,w_{i,M}$ span $W_i$. By Proposition~\ref{prop:block} there is a vector $w_i\in W_i$ with
$\Phi(w_i)=\sum_\nu\Phi(w_{i,\nu})$. By (F3) we get $\Phi(w_1+\dots+w_m)=\sum_\nu\Phi(v_\nu)=p$.
\end{proof}

\section{Double blocks}\label{sec:double}

\begin{proof}[Proof of Proposition~\ref{prop:block} for double blocks]
Let $W=W'\oplus W''$, $a$ and $k$ be as in Lemma~\ref{lem:blocks}, and let $p=\Phi(w_1)+\dots+\Phi(w_M)$. For
$l=(\alpha,\beta,\gamma)\in\EE$ the operator $B_l$ has on $W'$ the only eigenvalue
$\lambda(l)=\alpha+\frac12(\beta a+\bar\beta k)+\gamma ka$. The map $\lambda:\EE\to\CC$ is linear over $\RR$, and $\lambda(1,0,0)=1$. If its
image were $\RR$, then $a+k$ and $\iu(a-k)$ would be real, which means $k=\bar a$. So $\lambda$ is onto, and its kernel $L_0$ has
dimension $2$. The restrictions of the operators $B_l$, $l\in L_0$, to $W'$ form a real vector space $\mathcal D$ of dimension at most $2$. The pairs $(D,v')$
with $D\in\mathcal D$, $|D|=1$ (for some norm), $v'\in W'$ and $Dv'=0$ form a semialgebraic set of dimension at most $1+(2\dim W'-2)$, because the kernel of
$D$ has at least the real codimension $2$. So its projection to $W'$ has no interior points, and there is a vector $v'\ne0$ in $W'$ such that, for $l\in L_0$, we
have $B_lv'=0$ only if $B_l=0$ on $W'$. This is also true for $l\notin L_0$, because then $B_l$ is invertible on $W'$.

For $v''\in W''$ consider the functional $l\mapsto2\re[B_lv',v'']$. These functionals form a real vector space $F$. Let $l\in\EE$ be a
common zero of all elements of $F$. Then $[B_lv',v'']=0$ for all $v''\in W''$. Since the form is not degenerate on $W$ and vanishes on
$W'$, it follows that $B_lv'=0$, and hence $B_l=0$ on $W'$. For $u'\in W'$ and $u''\in W''$ we get $[u',B_lu'']=[B_lu',u'']=0$. So $B_l=0$ on
$W''$ as well, and $l(p)=\sum_\nu[B_lw_\nu,w_\nu]=0$. We have shown that the functional $l\mapsto l(p)$ vanishes at all common zeros of
$F$. So it belongs to $F$, and there is a $v''\in W''$ with
\[
  l(p)=2\re[B_lv',v'']=[B_l(v'+v''),v'+v'']=l(\Phi(v'+v''))\qquad\text{for all }l\in\EE .
\]
Here we used that $W'$ and $W''$ are invariant and that the form vanishes on both. This means $p=\Phi(v'+v'')$.
\end{proof}

\section{Simple blocks}\label{sec:simple}

\subsection{The idea}

By (F4) we may assume that $0$ is the only eigenvalue of $A$ and $A'$. Then $A=N$ and $A'=N'$ are commuting nilpotent operators,
and we look for a vector $w$ for which $[w,w]$, $[Nw,w]$ and $[Nw,Nw]$ have prescribed values. Here is an example. Let
$[v,v]=2\re(\bar v_1v_4)+|v_2|^2+|v_3|^2$ on $\CC^4$, and let $Nv=(v_3,v_4,0,0)^T$. Then $N'v=(v_2,0,v_4,0)^T$ and
\begin{equation}\label{eq:four}
  \Phi(v)=\bigl(2\re(\bar v_1v_4)+|v_2|^2+|v_3|^2,\ \bar v_2v_4+v_3\bar v_4,\ |v_4|^2\bigr).
\end{equation}
The last entry depends only on $v_4$. If we have found a $v_4\ne0$ for which it is right, we can give the second entry any value by the
choice of $v_2$ and $v_3$, and then the first entry any value by the choice of $v_1$. Only the first of these steps is quadratic, the
other ones are linear. (The shell of $N$ consists of the open half space $r>0$ and the point $(0,0)$.)

In general the role of $v_4$ is played by the class $u$ of $w$ modulo $NW+N'W$. Some of our equations depend only on $u$. They form a
space $T_1$. After the choice of $u$ we change $w$ by vectors in $NW+N'W$, then by vectors in $N^2W+NN'W+N'^2W$, and so on. In every step
some more equations are satisfied, those from the earlier steps stay true, and the equations for the change are linear. This works
unless $u$ belongs to an exceptional set $\Bad$. So the main point is to find $u\notin\Bad$ that satisfies the equations from $T_1$. We
shall see that $\Bad$ lies in finitely many proper subspaces, and that at most two real equations for $u$ remain, so that
Lemma~\ref{lem:TH} can be used.

\subsection{Preparations}

Let $W$ be a simple block with $A=N$ and $A'=N'$ nilpotent. Let $\Alg$ be the commutative algebra of operators on $W$ that is generated by $N$,
$N'$ and $1$, and let $\mm$ be the ideal of $\Alg$ that is generated by $N$ and $N'$. All elements of $\mm$ are nilpotent. The power $\mm^j$ is
spanned by the products $N^bN'^c$ with $b+c\ge j$. So $\mm^0=\Alg$, and $\mm^j=0$ for large $j$. We write $x^{[*]}$ for the adjoint of $x\in\Alg$.
Taking adjoints exchanges $N$ and $N'$ and maps $\mm^j$ onto itself. Hence $\mm^j$ is spanned by its selfadjoint elements. We write $\mm^jW$ for
the span of all vectors $xw$ with $x\in\mm^j$ and $w\in W$. In particular $\mm W=NW+N'W$. Let $K=\ker N\cap\ker N'$. This space is not $0$, since it
contains the last space $\mm^jW$ that is not $0$. From $[Nv,w]=[v,N'w]$ and $[N'v,w]=[v,Nw]$ we get, with orthogonal complements for the form,
\begin{equation}\label{eq:perp}
  (\mm W)^\perp=K\qquad\text{and}\qquad K^\perp=\mm W .
\end{equation}
Suppose that $[k,k]\ne0$ for some $k\in K$. Then $W$ is the orthogonal sum of the invariant subspaces $\CC k$ and $(\CC k)^\perp$, and so
$W=\CC k$. In this case $\Phi(w)=([w,w],0,0)$, all numbers $[w,w]$ with $w\ne0$ have the same sign, and Proposition~\ref{prop:block} is clear. So from
now on let $[k,k]=0$ for all $k\in K$. Then the form vanishes on $K$, and $K\subset\mm W$ by \eqref{eq:perp}. We put
\[
  U=W/\mm W .
\]
Then $U\ne0$, since $W=\mm W$ would imply $W=\mm^jW=0$ for large $j$. For $k\in K$ and the class $u\in U$ of $w\in W$ we write
$[k,u]=[k,w]$. By \eqref{eq:perp} this is well defined, and
\begin{equation}\label{eq:dual}
  \text{for every $k\ne0$ in $K$ there is a $u\in U$ with $[k,u]\ne0$, and vice versa.}
\end{equation}
Let $T=\CC\times\RR$. For $t=(\beta,\gamma)\in T$ let $D_t=\frac12(\beta N+\bar\beta N')+\gamma N'N$. This is a selfadjoint element of $\mm$, and
$[D_tw,w]=\re(\beta[Nw,w])+\gamma[Nw,Nw]$. Let $w_1,\dots,w_M$ be vectors that span $W$, and put
\[
  h_0=\sum_\nu[w_\nu,w_\nu],\qquad q(t)=\sum_\nu[D_tw_\nu,w_\nu]\quad(t\in T).
\]
The function $q$ is linear over $\RR$. The equation $\Phi(w)=\sum_\nu\Phi(w_\nu)$ is equivalent to
\begin{equation}\label{eq:goal}
  [w,w]=h_0\qquad\text{and}\qquad[D_tw,w]=q(t)\quad\text{for all }t\in T .
\end{equation}

\subsection{The spaces \texorpdfstring{$T_j$}{Tj}}

For $j\ge0$ let $T_j$ be the set of all $t\in T$ with $D_t\mm^j=0$, that is, $D_tx=0$ for all $x\in\mm^j$. These are real subspaces of $T$ with
$T_0\subset T_1\subset T_2\subset\cdots$, and $T_j=T$ for large $j$. Let $g=(0,1)\in T$, so that $D_g=N'N$.

\begin{lemma}\label{lem:T}
Let $j\ge0$.
\begin{enumerate}
\item[(a)] If $T_{j+1}=T$, then $g\in T_j$.
\item[(b)] If $\dim T_j\ge2$, then $g\in T_j$.
\item[(c)] $\dim T_{j+1}\le\dim T_j+2$.
\item[(d)] If $\dim T_j=2$, then $T_{j+1}=T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $T_{j+1}=T$, then $(\beta N+\bar\beta N')\mm^{j+1}=0$ for $\beta=1$ and for $\beta=\iu$, and so $N\mm^{j+1}=0$. Hence
$N'N\mm^j\subset N\mm^{j+1}=0$.

(b) This is clear if $T_j=T$. Let $\dim T_j=2$, and suppose that $g\notin T_j$. Then for every $\beta\in\CC$ there is exactly one $\gamma$ with
$(\beta,\gamma)\in T_j$, and it depends linearly on $\beta$ over $\RR$. So $\gamma=\re(\beta e)$ with a constant $e\in\CC$, and
\[
  \bigl(\beta(N+eN'N)+\bar\beta(N'+\bar eN'N)\bigr)\mm^j=0\qquad\text{for all }\beta\in\CC .
\]
With $\beta=1$ and $\beta=\iu$ we get $N(1+eN')\mm^j=0$. The operator $1+eN'$ is invertible in $\Alg$, so $(1+eN')\mm^j=\mm^j$ and $N\mm^j=0$. By
taking adjoints we get $N'\mm^j=0$. So $T_j=T$, a contradiction.

(c) Otherwise $T_j=0$ and $T_{j+1}=T$. This contradicts (a).

(d) By (b), $T_j$ is spanned by $g$ and an element $(\beta,0)$ with $\beta\ne0$. So $N'N\mm^j=0$ and $(\beta N+\bar\beta N')\mm^j=0$. We multiply the
second equation by $N$ and by $N'$ and get $N^2\mm^j=N'^2\mm^j=0$. Since $\mm^{j+1}=N\mm^j+N'\mm^j$, it follows that
$N\mm^{j+1}=N'\mm^{j+1}=0$.
\end{proof}

So the sequence $\dim T_0,\dim T_1,\dots$ consists of zeros, then ones, then at most one $2$, and then only threes, where zeros and ones can be missing. It does not go
from $0$ to $3$ in one step, and it does not start with $3$, since $T_0=T$ means $N=0$ and $W=K\subset\mm W=0$. Table~\ref{tab:T} contains an example
for every beginning that is treated differently in the proof of Proposition~\ref{prop:choice}. There $J_m$ is the nilpotent Jordan block
of order $m$ with ones above the diagonal, and the form is the direct sum of the forms $\pm\sum_{i}x_i\bar y_{m+1-i}$, for which $J_m$ is
selfadjoint. The space $T_j$ consists of all $t$ for which every summand of $D_t$ becomes $0$ if we multiply it by $J_m^j$. So every line can be
checked by hand.

\begin{table}[ht]
\centering
\begin{tabular}{lcll}
\toprule
$\dim T_0,\dim T_1,\dots$ & $s$ & $N$ & $D_t$ for $t=(x+\iu y,\gamma)$\\
\midrule
$0,0,2,3$ & $0$ & $J_3\oplus\iu J_4$ & $(xJ_3+\gamma J_3^2)\oplus(-yJ_4+\gamma J_4^2)$\\
$1,1,2,3$ & $0$ & $J_4$ & $xJ_4+\gamma J_4^2$\\
$2,3$ & $1$ & $J_2$ & $xJ_2$\\
$1,2,3$ & $1$ & $J_3$ & $xJ_3+\gamma J_3^2$\\
$0,1,2,3$ & $1$ & $\iu J_4+J_4^3$ & $-yJ_4+\gamma J_4^2+xJ_4^3$\\
$0,1,3$ & $1$ & $J_3\oplus\iu J_3$ & $(xJ_3+\gamma J_3^2)\oplus(-yJ_3+\gamma J_3^2)$\\
$1,3$ & $2$ & $J_2\oplus\iu J_2$ & $xJ_2\oplus(-yJ_2)$\\
$0,2,3$ & $2$ & $J_2\oplus\iu J_3$ & $xJ_2\oplus(-yJ_3+\gamma J_3^2)$\\
\bottomrule
\end{tabular}
\caption{Examples for the dimensions of $T_0,T_1,\dots$ (all further ones are $3$), with $s=\dim T_1-\dim T_0$. Those with two summands are not
blocks, but from \eqref{eq:perp} on this section uses only that the form is not degenerate and vanishes on $K$. The block in \eqref{eq:four} has the
dimensions $0,1,3$.}
\label{tab:T}
\end{table}

\subsection{From the class to the vector}

Let $t\in T_1$. Then $D_t$ vanishes on $\mm W$. Since $D_t$ is selfadjoint, the number $[D_tw,w]$ depends only on the class $u$ of $w$ in $U$. We
denote it by $b_t(u)$. This is a Hermitian form on $U$, and
\begin{equation}\label{eq:qb}
  q(t)=\sum_\nu b_t(u_\nu)\quad(t\in T_1),
\end{equation}
where $u_\nu$ is the class of $w_\nu$. The classes $u_1,\dots,u_M$ span $U$.

More generally let $j\ge0$, $t\in T_{j+1}$ and $x\in\mm^j$. Since $D_t\mm^{j+1}=0$, the operator $D_tx$ vanishes on $\mm W$, and its values lie in $K$. So
$D_txu\in K$ is defined for $u\in U$. Let $\Bad$ be the set of all $u\in U$ for which there are an index $j\ge1$ and an element $t\in T_{j+1}$,
$t\notin T_j$, such that $D_txu=0$ for all $x\in\mm^j$.

\begin{proposition}\label{prop:lift}
Let $u\in U$, $u\ne0$, $u\notin\Bad$, and suppose that $b_t(u)=q(t)$ for all $t\in T_1$. Then there is a vector $w\in W$ in the class $u$ that
satisfies \eqref{eq:goal}.
\end{proposition}

\begin{proof}
We construct vectors $v_1,v_2,\dots$ in the class $u$ such that $[D_tv_j,v_j]=q(t)$ for all $t\in T_j$. Any vector in the class $u$ can be taken for $v_1$.
Let $j\ge1$, and suppose that $v_j$ has been found. We look for $v_{j+1}$ in the form $v_j+r$ with $r\in\mm^jW$.

For $t\in T_j$ we have $D_tr=0$ and $[D_tv_j,r]=[v_j,D_tr]=0$. So $[D_t(v_j+r),v_j+r]=q(t)$ is still true. Now let $t\in T_{j+1}$. For
$x,y\in\mm^j$ and $w,w'\in W$ we have $[D_txw,yw']=[D_ty^{[*]}xw,w']=0$, because $y^{[*]}x\in\mm^{2j}\subset\mm^{j+1}$. Hence $[D_tr,r]=0$, and
$[D_t(v_j+r),v_j+r]=[D_tv_j,v_j]+2\re[D_tr,v_j]$. So we need
\begin{equation}\label{eq:linear}
  2\re[D_tr,v_j]=q(t)-[D_tv_j,v_j]\qquad\text{for all }t\in T_{j+1}.
\end{equation}
The right side is a linear functional on $T_{j+1}$ that vanishes on $T_j$. The left sides, for all $r\in\mm^jW$, form a real vector space
$F$ of linear functionals on $T_{j+1}$. Let $t\in T_{j+1}$ be a common zero of all elements of $F$. Then $[D_txw,v_j]=0$ for all $x\in\mm^j$ and $w\in W$, that
is, $[w,D_tx^{[*]}v_j]=0$. So $D_txv_j=0$ for all $x\in\mm^j$. Since $u\notin\Bad$, this implies $t\in T_j$. We have shown that the functional on
the right side of \eqref{eq:linear} vanishes at all common zeros of $F$. So it belongs to $F$, and $r$ exists.

After finitely many steps we have a vector $v$ in the class $u$ with $[D_tv,v]=q(t)$ for all $t\in T$. By \eqref{eq:dual} there is a $k\in K$ with
$[k,v]\ne0$. We multiply $k$ by a complex number to get $2\re[k,v]=h_0-[v,v]$. The form vanishes on $K$, and $D_tk=0$ for all $t$. So
$w=v+k$ satisfies \eqref{eq:goal}.
\end{proof}

\subsection{The exceptional set}

\begin{lemma}\label{lem:bad}
$\Bad$ is contained in the union of finitely many proper complex subspaces of $U$.
\end{lemma}

\begin{proof}
Only finitely many $j\ge1$ satisfy $T_{j+1}\ne T_j$. We fix one of them. For $t\in T_{j+1}$, $t\notin T_j$, let $U(t)$ be the space of all $u\in U$ with
$D_txu=0$ for all $x\in\mm^j$. It is different from $U$, because $D_t\mm^j\ne0$. It does not change if we add an element of $T_j$ to $t$ or
multiply $t$ by a real number that is not $0$. So if $\dim T_{j+1}=\dim T_j+1$, there is only one space $U(t)$.

Otherwise $\dim T_{j+1}=\dim T_j+2$ by Lemma~\ref{lem:T}(c). Let $t$ and $t'$ be linearly independent modulo $T_j$, and let $u\in U(t)$, $u'\in U(t')$ and
$x\in\mm^j$. Then $[D_txu,u']=0$. The adjoint of $x$ lies in $\mm^j$, and so $[D_{t'}xu,u']=[u,D_{t'}x^{[*]}u']=0$ as well. Since $T_{j+1}$ is spanned
by $T_j$, $t$ and $t'$, we get
\begin{equation}\label{eq:orth}
  [D_sxu,u']=0\qquad\text{for all }s\in T_{j+1}\text{ and }x\in\mm^j .
\end{equation}
Let $L$ be the sum of all spaces $U(t)$. It is the sum of finitely many of them, $L=U(t_1)+\dots+U(t_m)$. If $t$ is not a multiple of one of
the $t_i$ modulo $T_j$, then by \eqref{eq:orth} $U(t)$ is contained in
\[
  L'=\{u\in L: [D_sxu,u']=0\text{ for all }u'\in L,\ s\in T_{j+1},\ x\in\mm^j\}.
\]
If we had $L'=U$, then also $L=U$, and $D_sx=0$ for all $s\in T_{j+1}$ and $x\in\mm^j$ by \eqref{eq:dual}, that is, $T_{j+1}=T_j$. So $L'$ is a
proper subspace, and all spaces $U(t)$ are contained in the union of $U(t_1),\dots,U(t_m)$ and $L'$.
\end{proof}

For example, if $N=J_3\oplus\iu J_3$ as in Table~\ref{tab:T}, then $U=\CC^2$, and $\Bad$ is the union of the two lines $u_1=0$ and $u_2=0$, which belong to
$t=(1,0)$ and to $t=(\iu,0)$.

\subsection{The choice of the class}

\begin{proposition}\label{prop:choice}
There is a class $u\in U$ with $u\ne0$, $u\notin\Bad$ and $b_t(u)=q(t)$ for all $t\in T_1$.
\end{proposition}

\begin{proof}
The map $t\mapsto b_t$ from $T_1$ to the Hermitian forms on $U$ is linear over $\RR$. Its kernel is $T_0$, because $b_t=0$ means $[D_tw,w]=0$ for all
$w\in W$, and so $D_t=0$. Let $s=\dim T_1-\dim T_0$, and let $t_1,\dots,t_s$ span $T_1$ modulo $T_0$. Then the forms $b_{t_1},\dots,b_{t_s}$ are
linearly independent over $\RR$, and we need only $b_{t_i}(u)=q(t_i)$ for these elements. By Lemma~\ref{lem:T}(c) we have $s\le2$.
By Lemma~\ref{lem:bad} every nonempty open subset of $U$ contains elements $u\ne0$ that are not in $\Bad$.

\smallskip
\emph{The case $s=0$.} Any $u\ne0$ that is not in $\Bad$ has the required properties.

\smallskip
\emph{The case $s=1$.} Let $b=b_{t_1}\ne0$. By \eqref{eq:qb}, $q(t_1)$ is the sum of the numbers $b(u_\nu)$. First let $q(t_1)\ne0$. Then the set of all
$u$ for which $b(u)$ has the same sign as $q(t_1)$ is open and not empty. So it contains an element that is not in $\Bad$, and a positive
multiple of this element satisfies $b(u)=q(t_1)$. Now let $q(t_1)=0$. Then $b$ is indefinite by Lemma~\ref{lem:span}. By
Lemma~\ref{lem:zeros}(a) the zeros of $b$ are not contained in the union of the subspace $0$ and the subspaces of Lemma~\ref{lem:bad}. So
there is a zero $u\ne0$ of $b$ that is not in $\Bad$.

\smallskip
\emph{The case $s=2$ and $T_1=T$.} Then $\Bad$ is empty, and $N'N=0$ by Lemma~\ref{lem:T}(a). So we need $u\ne0$ with $[Nu,u]=z_0$, where
$z_0=\sum_\nu[Nu_\nu,u_\nu]$. By Lemma~\ref{lem:TH}, applied to the real and the imaginary part, there is a $u\in U$ with this property. If $z_0\ne0$, then
$u\ne0$. Let $z_0=0$, and suppose that $[Nu,u]\ne0$ for all $u\ne0$. We choose an inner product on $U$. The numbers $[Nu,u]$ for the vectors $u$ of
length $1$ form a compact convex set that does not contain $0$. So there is a $\beta\in\CC$ with $\re(\beta[Nu,u])>0$ for all $u\ne0$. This contradicts
$\sum_\nu\re(\beta[Nu_\nu,u_\nu])=\re(\beta z_0)=0$.

\smallskip
\emph{The case $s=2$ and $\dim T_1=2$.} Then $T_0=0$, and by Lemma~\ref{lem:T}(b) and (d) we have $g\in T_1$ and $T_2=T$. So $T_1$ is spanned by $g$ and an
element $(\beta,0)$ with $|\beta|=1$. By (F4) we may replace $N$ by $\beta N$ and $N'$ by $\bar\beta N'$, and so we may assume $\beta=1$. Let $P=N'N$ and
$S=N+N'$. Then $P\mm=S\mm=0$, and the forms $b_P(u)=[Pu,u]$ and $b_S(u)=[Su,u]$ are linearly independent over $\RR$. From $SN=SN'=0$ we get
$N^2=N'^2=-P$. Let $t=(\beta,\gamma)\in T$, $t\notin T_1$. This means $\imp\beta\ne0$. For $x\in\mm$ we have $N'x=-Nx$ and $Px=0$, hence
$D_tx=\iu\imp(\beta)Nx$. Since $NN=-P$, $NN'=P$ and $N\mm^2=0$, we have $D_txu=0$ for all $x\in\mm$ if and only if $Pu=0$. So $\Bad$ is the radical of
the form $b_P$. Let $q_P$ and $q_S$ be the sums of the numbers $b_P(u_\nu)$ and $b_S(u_\nu)$. We need a vector $u$ outside of the radical of $b_P$ with
$b_P(u)=q_P$ and $b_S(u)=q_S$.

By Lemma~\ref{lem:TH} the set $E=\{(b_P(u),b_S(u)): u\in U\}$ is a convex cone, and it contains $(q_P,q_S)$. If $q_P\ne0$, we are done, since
$b_P(u)\ne0$ implies that $u$ is not in the radical. Let $q_P=0$. Then $b_P$ is indefinite by Lemma~\ref{lem:span}. Let $Z$ and $Z'$ be the sets of
Lemma~\ref{lem:zeros} for $f=b_P$. We have to show that $q_S\in b_S(Z')$. Since $Z'$ is connected and contains with every vector its multiples by real
numbers $c\ne0$, the set $b_S(Z')$ is an interval that contains with every number all its positive multiples. If $b_S$ has a positive (negative) value
on $Z$, then it has one on $Z'$, by Lemma~\ref{lem:zeros}(b). If $q_S\ne0$, then $q_S$ is a value of $b_S$ on $Z$, because $(0,q_S)\in E$. So
$b_S(Z')$ contains a number with the same sign, and hence $q_S$. If $q_S=0$, we claim that $E=\RR^2$. Otherwise the convex cone $E$ lies in a closed
half plane, that is, there are real numbers $(x,y)\ne(0,0)$ with $xb_P(u)+yb_S(u)\ge0$ for all $u\in U$. For $u_1,\dots,u_M$ these values have the sum
$xq_P+yq_S=0$. So $xb_P+yb_S=0$ by Lemma~\ref{lem:span}, which contradicts the linear independence. Hence $E=\RR^2$, and $b_S$ has positive and negative
values on $Z$. So the interval $b_S(Z')$ contains $0$.
\end{proof}

Propositions~\ref{prop:choice} and~\ref{prop:lift} give a vector $w$ that satisfies \eqref{eq:goal}. This proves Proposition~\ref{prop:block} for
simple blocks and completes the proof of Theorem~\ref{thm:cone}.

\section{The closure}\label{sec:closure}

\begin{proposition}\label{prop:closure}
Let $(A,A')$ be a normal pair on a space $V$ with a form that is not degenerate. Then the closure of $\Phi(V)$ is a polyhedral cone: there are
finitely many functionals $l_1,\dots,l_k$, $k\ge0$, such that it consists of all $p\in\EE$ with $l_i(p)\ge0$ for $i=1,\dots,k$.
\end{proposition}

\begin{proof}
Let $C^*$ be the dual cone, that is, the set of all $l\in\EE$ with $l(\Phi(v))=[B_lv,v]\ge0$ for all $v\in V$. By Theorem~\ref{thm:cone}, $\Phi(V)$ is
a convex cone. So its closure is the set of all $p\in\EE$ with $l(p)\ge0$ for all $l\in C^*$ \cite[Theorem 14.1]{Ro}, and it is polyhedral if $C^*$ is
polyhedral \cite[Corollary 19.2.2]{Ro}. Since $V$ is an orthogonal sum of blocks, $C^*$ is the intersection of the corresponding cones for the blocks. So it
is enough to show that $C^*$ is polyhedral if $V=W$ is a block.

Let $W=W'\oplus W''$ be a double block. Then $[B_l(w'+w''),w'+w'']=2\re[B_lw',w'']$ for $w'\in W'$ and $w''\in W''$. We can replace $w''$ by $-w''$. So
$l\in C^*$ implies $[B_lw',w'']=0$ for all $w'$ and $w''$, and thus $B_l=0$. Hence $C^*=\{l: B_l=0\}$ is a linear subspace.

Let $W$ be a simple block. By (F4) we may assume that $A=N$ and $A'=N'$ are nilpotent, and we use the notation of Section~\ref{sec:simple}. For
$l=(\alpha,\beta,\gamma)$ and $t=(\beta,\gamma)$ we have $B_l=\alpha+D_t$. If $\dim W=1$, then $N=0$, and $C^*$ is given by $\alpha\ge0$ or by
$\alpha\le0$. If $\dim W>1$, then the form is indefinite, because it vanishes on $K\ne0$ and is not degenerate. We claim that in this case
\[
  C^*=\{(0,t): t\in Q\},\qquad Q=\{t\in T_1: [D_tw,w]\ge0\text{ for all }w\in W\}.
\]
Let $l=(\alpha,t)\in C^*$. If $y\in\mm$ is selfadjoint, then $1+y=G^2$ with an invertible selfadjoint operator $G\in\Alg$, given by the binomial series
for $(1+y)^{1/2}$, which is a finite sum. Hence
\begin{equation}\label{eq:square}
  [B_l(1+y)w,w]=[B_lGw,Gw]\ge0\qquad\text{for all }w\in W .
\end{equation}
If $\alpha\ne0$, then $B_l/\alpha$ has an inverse of the form $1+y$ with a selfadjoint $y\in\mm$, and \eqref{eq:square} says that $\alpha[w,w]\ge0$ for all $w$. This
is not true, because the form is indefinite. So $\alpha=0$ and $B_l=D_t$. With $xy$ in place of $y$, \eqref{eq:square} gives $[D_tw,w]+x[D_tyw,w]\ge0$ for all
real $x$. So $[D_tyw,w]=0$ for all $w$, and $D_ty=0$. Since $\mm$ is spanned by its selfadjoint elements, we get $t\in T_1$. This proves the claim.

The set $Q$ is a closed convex cone. If $\dim T_1\le2$, it is polyhedral, as every closed convex cone in a space of dimension at most $2$. If
$T_1=T$, then $N'N=0$ by Lemma~\ref{lem:T}(a), and $D_t$ does not depend on $\gamma$. So $Q$ is the product of a closed convex cone in the plane
$\CC$ and of $\RR$, and it is polyhedral as well.
\end{proof}

\section{Proof of the conjecture}\label{sec:proof}

\subsection{The shape of \texorpdfstring{$H$}{H}-normal matrices}

Let $H$ and $A$ be as in Theorem~\ref{thm:main}. If $S$ is a unitary matrix, we can replace $H$ by $S^*HS$ and $A$ by $S^*AS$. This does not change the shell,
and \eqref{eq:normal} stays true, since $(S^*HS)^+=S^*H^+S$. So we may assume
\[
  H=\begin{pmatrix}H_1&0\\0&0\end{pmatrix},\qquad A=\begin{pmatrix}A_{11}&A_{12}\\A_{21}&A_{22}\end{pmatrix}
\]
with an invertible Hermitian matrix $H_1$ of order $m\ge1$. (If $H$ is invertible, then $m=n$, and the other blocks are absent.) We use
the form $[x,y]=y^*H_1x$ on $X=\CC^m$. Since $H^+$ has the block $H_1^{-1}$ and zeros elsewhere, \eqref{eq:normal} is equivalent to
\begin{equation}\label{eq:conditions}
  A_{11}^*H_1A_{11}=H_1A_{11}H_1^{-1}A_{11}^*H_1,\qquad A_{11}^*H_1A_{12}=0,\qquad A_{12}^*H_1A_{12}=0 .
\end{equation}
The first equation says that $A_{11}$ commutes with its adjoint $A_{11}'=H_1^{-1}A_{11}^*H_1$. So $(A_{11},A_{11}')$ is a normal pair on $X$. Let $\Phi$ be the
map of this pair. For $v=(x,y)$ with $x\in X$ and $y\in\CC^{n-m}$ the equations \eqref{eq:conditions} give
\begin{equation}\label{eq:values}
  [v,v]=[x,x],\qquad[Av,v]=[A_{11}x,x]+[A_{12}y,x],\qquad[Av,Av]=[A_{11}x,A_{11}x].
\end{equation}

\subsection{The case \texorpdfstring{$A_{12}=0$}{A12=0}}\label{ssec:zero}

This includes the case that $H$ is invertible. By \eqref{eq:values} the shell is the set of all $(z,r)$ with $(1,z,r)\in\Phi(X)$. Since $\Phi(X)$ is
convex by Theorem~\ref{thm:cone}, the shell is convex. Let $l_1,\dots,l_k$ be the functionals of Proposition~\ref{prop:closure}, and
let $(z,r)$ be a point with $l_i(1,z,r)\ge0$ for all $i$. Then $(1,z,r)$ is the limit of a sequence $p_\nu\in\Phi(X)$. The first entry $h_\nu$ of $p_\nu$ tends
to $1$, and $h_\nu^{-1}p_\nu\in\Phi(X)$ for large $\nu$. So $(z,r)$ is a limit of points of the shell. This shows that the closure of the shell is the
set of all $(z,r)$ with $l_i(1,z,r)\ge0$ for all $i$, a polyhedral set.

\subsection{The case \texorpdfstring{$A_{12}\ne0$}{A12 not 0}}

Let $X_0$ be the space of all $x\in X$ with $[A_{12}y,x]=0$ for all $y$. It is a proper subspace of $X$. For $x\notin X_0$ the numbers $[A_{12}y,x]$, with
$y\in\CC^{n-m}$, run through all of $\CC$. So with
\[
  I=\{[A_{11}x,A_{11}x]: x\in X,\ [x,x]=1\},\qquad I'=\{[A_{11}x,A_{11}x]: x\in X\setminus X_0,\ [x,x]=1\}
\]
we get from \eqref{eq:values}
\begin{equation}\label{eq:between}
  \CC\times I'\subset\shell\subset\CC\times I .
\end{equation}

\emph{The closure.} The open set of all $x\in X$ with $[x,x]>0$ is connected. It remains connected if we remove $X_0$, whose real codimension is at least $2$. The
continuous function $[A_{11}x,A_{11}x]/[x,x]$ maps the rest onto $I'$. So $I'$ is an interval. It is dense in $I$: if $x\in X_0$, $[x,x]=1$ and
$x'\notin X_0$, then $x+\varepsilon x'\notin X_0$ for all $\varepsilon\ne0$, and these vectors tend to $x$ for $\varepsilon\to0$. Hence $I'$ and $I$ are intervals with the
same closure, and $I\setminus I'$ consists of end points of $I$. By \eqref{eq:between} the closure of the shell is the product of $\CC$ and the closure of $I$. This is a
polyhedral set.

\emph{The points over an end point.} Let $\rho\in I$, $\rho\notin I'$. Then $\rho$ is the smallest or the largest element of $I$. We assume that it is the
smallest one, the other case is the same with reversed signs. Let $f(x,x')=[A_{11}x,A_{11}x']-\rho[x,x']$. This is a Hermitian form with $f(x)\ge0$ whenever
$[x,x]>0$, and there is an $x_1$ with $[x_1,x_1]=1$ and $f(x_1)=0$. Suppose that $f(x_0)<0$ for some $x_0\in X$. We choose $\omega$ with $|\omega|=1$ and
$\re f(x_1,\omega x_0)\le0$. For small $\varepsilon>0$ and $x=x_1+\varepsilon\omega x_0$ we have $[x,x]>0$, but
$f(x)=2\varepsilon\re f(x_1,\omega x_0)+\varepsilon^2f(x_0)<0$, a contradiction. So $f$ is positive semidefinite, and its zeros form its radical
$X_1=\ker(A_{11}'A_{11}-\rho)$, which is an invariant subspace. For $[x,x]=1$ we have $[A_{11}x,A_{11}x]=\rho$ if and only if $x\in X_1$, and such an $x$ lies in
$X_0$, because $\rho\notin I'$. So by \eqref{eq:values} the points of the shell with second entry $\rho$ are the points $(z,\rho)$ with $(1,z,\rho)\in\Phi(X_1)$. By
Theorem~\ref{thm:cone} for the space $X_1$, on which the form may be degenerate, they form a convex set.

\emph{The shell is convex.} Let $(z,r)$ and $(z',r')$ be points of the shell with $r\le r'$. If $r=r'\in I'$, the segment between them lies in
$\CC\times\{r\}\subset\shell$. If $r=r'\notin I'$, it lies in the shell by the last paragraph. If $r<r'$, then the second entries of all points of the segment
other than its end points are interior points of $I$. They belong to $I'$, and so the segment lies in the shell by \eqref{eq:between}. This
completes the proof of Theorem~\ref{thm:main}.\qed

\subsection{Remarks on singular \texorpdfstring{$H$}{H}}

An end point $\rho\in I\setminus I'$ can occur: if $H_1$ and $A_{11}$ are the matrices of the form and of $N$ in \eqref{eq:four} and $A_{12}$ is the first unit
vector, then $I=[0,\infty)$ and $I'=(0,\infty)$.

We have used only unitary changes of coordinates. If we replace $(H,A)$ by $(S^*HS,S^{-1}AS)$ with an arbitrary invertible matrix $S$, then the shell does not
change, but for singular $H$ the condition \eqref{eq:normal} can be destroyed, contrary to \cite[Lemma 2.2]{BLMMR}. For example, let $H=\diag(1,-1,0)$, and let $A$ have the rows
$(0,0,1),(0,0,1),(0,0,0)$ and $S$ the rows $(1,0,0),(0,1,0),(1,0,1)$. Then $S^*HS=H$ and $A$ is $H$-normal, but $S^{-1}AS$ is not. The lemma is right if $S$ is the
product of a unitary matrix and a block diagonal one, and this is enough for its applications in \cite{BLMMR}.

Mehl and Trunk \cite{MT} proposed another definition of $H$-normal matrices for singular $H$. It is equivalent to $A_{12}=0$ and the first equation in
\eqref{eq:conditions} \cite[Proposition 4.2]{MT}. So these matrices are covered by Section~\ref{ssec:zero}.

\section{Remarks and open questions}

\emph{Normality.} Theorem~\ref{thm:main} is not true without the assumption that $A$ is $H$-normal. For $H=I$ and $H=\diag(1,-1)$ in Table~\ref{tab:three} the
shell contains with $(z,r)$ also $(-z,r)$, but for $z\ne0$ it does not contain the midpoint $(0,r)$. On the other hand, $H$-normality is not necessary for the
conclusion if $H$ is indefinite. Let $H=\diag(1,-1)$, and let $A$ have the rows $(1,2)$ and $(0,-1)$. This matrix is not $H$-normal. For $z=[Av,v]$ one finds
$\re z=|v_1+v_2|^2$ and $[Av,Av]=2\re z-[v,v]$, and the shell is the open half plane of all points $(z,2\re z-1)$ with $\re z>0$.

\smallskip
\emph{One more form.} Theorem~\ref{thm:cone} becomes false if we add the form $[A^2v,v]$. Let $V$ have the basis $k_1,k_2,f_1,f_2,f_3,f_4,e_1,e_2$, and let the only products of basis
vectors that are not $0$ be
\[
  [k_1,e_1]=[k_2,e_2]=[f_1,f_1]=[f_3,f_3]=[f_2,f_3]=1,\qquad[f_2,f_2]=[f_4,f_4]=-1
\]
and those that follow by symmetry. Let $A$ map $e_1,e_2,f_2,f_3,f_4$ to $f_1,f_2,k_1,k_1,-k_2$, let $A'$ map $e_1,e_2,f_1,f_2,f_3$ to
$f_3,f_4,k_1,-k_2,k_2$, and let both map the other basis vectors to $0$. This is a normal pair. If $u_1$ and $u_2$ are the coordinates of $v$ that belong to $e_1$ and
$e_2$, then $[Av,Av]=|u_1|^2-|u_2|^2$ and $[A^2v,v]=\bar u_1u_2$. If both are $0$, then $u_1=u_2=0$, and this implies $[Av,v]=0$. But for $v=e_1+f_3$ and $v=e_2$ the
values of $([Av,v],[A^2v,v],[Av,Av])$ are $(1,0,1)$ and $(0,0,-1)$, and their sum $(1,0,0)$ is not a value.

\smallskip
\emph{Questions.} The shell is defined in \cite[Section 6]{BLMMR} also for bounded operators on a Hilbert space. Our proof uses finite dimension in an essential way.

\begin{question}
Let $H$ be a bounded selfadjoint operator with closed range on a Hilbert space, not negative semidefinite, and let $A$ be a bounded $H$-normal operator.
Is $\shell$ convex?
\end{question}

Theorem~\ref{thm:main} does not say which boundary points belong to the shell. For one Toeplitz block they are listed in \cite[Table 5.1]{BLMMR}.

\begin{question}
Which convex sets with polyhedral closure are shells of $H$-normal matrices?
\end{question}

\section{Programs}

Two programs in Python accompany this paper. They need no other packages, share no code, and run for less than a minute each. The proofs do not use them.

The program \file{verify.py} knows only the definitions. It reads $60$ pairs $(H,A)$ of order $2$ to $8$ from the file \file{matrices.json}, $9$ of them with singular
$H$, and checks \eqref{eq:normal}. For random pairs of points of the shell it shows that the midpoint belongs to the shell: it finds an approximate solution $v$ of the
equations and proves with whole numbers, by an inequality of Newton-Kantorovich type, that there is an exact solution near $v$. It also compares the closure with an
intersection of half spaces, and it checks the examples of this paper.

The program \file{second\_check.py} follows the proof. For blocks that it makes from forms on spaces of polynomials in $N$ and $N'$ it computes the spaces $T_j$, checks
Lemma~\ref{lem:T} and \eqref{eq:orth}, and constructs $w$ from vectors $w_1,\dots,w_M$ as in Propositions~\ref{prop:choice} and~\ref{prop:lift}. Only the solution of the
quadratic equations for the class $u$ is rounded, with an error below $10^{-30}$. For double blocks the construction is exact.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}